\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Edge operators and fixed-depth occupations in the planar Laughlin droplet},pdfauthor={Mingon Kim}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\K}{\mathcal K}
\newcommand{\CC}{\mathbb C}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\E}{\mathbb E}
\title{Edge operators and fixed-depth occupations\\in the planar Laughlin droplet}
\author{Mingon Kim\\[-1pt]
{\small Independent Researcher, Republic of Korea}\\[-1pt]
{\small ORCID \href{https://orcid.org/0009-0004-3573-9929}{0009-0004-3573-9929}}}
\date{14 December 2026}
\begin{document}
\maketitle

\begin{abstract}
For the planar Laughlin state of exponent three, we estimate the
compression of normally ordered one-particle operators to zero modes
at fixed excess degree. After subtracting the ground-state expectation,
the leading operator is a power-sum multiplier, its adjoint, or zero,
with error $O(n^{-1})$ in operator norm. We obtain the same rate for
inner products of fixed polynomial edge states and for convergence of
the occupation ratio at fixed depth $\ell$ to $\binom{\ell+2}{2}$.
One proof uses the planar spectral gap in all homogeneous degrees
and an exact recursion for radial moments. A second proof of the
moment and occupation estimates uses only the gap below the ground-state
degree together with a boundary fluctuation theorem. We also give
finite bounds at depth two and two local position estimates.
Lean verifies the finite radial recursion and selected identities.
The formal derivation of the rate has two explicit analytic hypotheses.
\end{abstract}

\section{The fixed-depth problem}
For a positive integer $m$, a scale $a>0$ and $n\ge1$, write
$\Delta_n(z)=\prod_{i<j}(z_i-z_j)$. Our expectation $\E_n$ has law
\[
 \frac{1}{Z_n}|\Delta_n(z)|^{2m}
 e^{-a\sum_i|z_i|^2}\prod_{i=1}^n d^2z_i
 \quad\text{on }\mathbb C^n.
\]
Here $Z_n$ normalizes Lebesgue measure with the displayed weight.
The normalized wave function is $Z_n^{-1/2}\Delta_n^m e^{-a\sum_i|z_i|^2/2}$.
At particle number $n+1$, let $p_{n,j}$ be $n+1$ times the squared
norm of the projection of the first coordinate of the normalized
wave function onto
\[
 \phi_j(z)=\left(\frac{a^{j+1}}{\pi j!}\right)^{1/2}z^j e^{-a|z|^2/2}.
\]
The largest occupied degree is $k=mn$. We ask how
$p_{n,k-\ell}/p_{n,k}$ approaches its limit for fixed $\ell$.
In the $n$-particle system set $w_i=z_i/\sqrt{k/a}$ and
$S_p=\sum_i w_i^p$ for $p\ge1$. The laws of these scaled quantities
are independent of $a$.

For the fermionic droplet Mitra and MacDonald \cite{mitramac} give
the exact adjacent ratio $m$ and the prediction for larger depths.
The polynomial inner products underlying these ratios also enter
the edge-state description of Dubail, Read and Rezayi \cite{drr}
and the effective expansion of Fern, Bondesan and Simon \cite{fbs}. We study the error for fixed polynomial degree and identify
the action of more general one-particle operators on these states.

\paragraph{What changes in this version.}
The first version \cite{v1} obtained a rate for fixed depth.
We give a second proof and identify the leading operators on the
space of edge states. The question of spatial clustering at
arbitrary interior separations at inverse temperature six remains open here.

\newpage
\paragraph{The spectral input.}
Pass to $a=1$ and use the one-variable Bargmann measure
$\pi^{-1}e^{-|z|^2}d^2z$. The monomials $e_j=z^j/\sqrt{j!}$
are orthonormal in its holomorphic subspace. For a pair let
$s=(z_i+z_j)/\sqrt2$ and $t=(z_i-z_j)/\sqrt2$. Write $P_{ij}^{(q)}$
for orthogonal projection onto degree $q$ in $t$ and put $H^{(q)}=\sum_{i<j}P_{ij}^{(q)}$ and $H=H^{(1)}$. Write
$D_n=3n(n-1)/2$. We distinguish two bounds, with $\gamma>0$
independent of $n$ and the total degree $L$. The first is
\begin{equation}
 H^2\ge\gamma H\quad\text{on every homogeneous antisymmetric block}.
 \tag{SG}\label{sg}
\end{equation}
The second, used only on blocks of degree $L<D_n$, is
\begin{equation}
 \ip{h}{Hh}\ge\gamma\norm{h}^2
 \quad\text{for homogeneous antisymmetric }h\text{ of degree }L<D_n .
 \tag{G}\label{gap}
\end{equation}
The planar result of \cite[Corollary~7.1]{gap} gives \eqref{sg}.
Section~\ref{normalization} checks the normalization and explains why
\eqref{sg} implies \eqref{gap}. For $m=3$ put $k=3n$,
$f=\Delta_n^3/\norm{\Delta_n^3}$ and
$L_p=k^{-p/2}\sum_i\partial_{z_i}^p$, the polynomial adjoint of
multiplication by $S_p$. Inner products are linear in the second variable.

\begin{theorem}\label{prop:edge-rates}
Assume \eqref{gap}. At $m=3$, for each fixed $p\ge1$,
\[
  \|L_p f\|=O_p(n^{-1/2}),\qquad
  \mathbb E_n|S_p|^2=\frac p3+O_p(n^{-1}).
\]
For any two fixed polynomials $P,Q$ in finitely many power sums,
with $G_p$ independent centred circular complex Gaussians such that
$\E|G_p|^2=p/3$,
\begin{equation}
 \ip{P(S)f}{Q(S)f}=\E_n[\overline{P(S)}Q(S)]
       =\mathbb E[\overline{P(G)}Q(G)]+O_{P,Q}(n^{-1}).
 \label{wick}
\end{equation}
Consequently, for each fixed $\ell$,
\[
 \frac{p_{n,3n-\ell}}{p_{n,3n}}=
             \binom{\ell+2}{2}+O_\ell(n^{-1}).
\]
All implicit constants can depend on the external gap. No spatial
clustering estimate enters. The degree and the depth are held fixed
as $n$ grows.
\end{theorem}

\paragraph{Action on the zero modes.}
In degree $D_n+d$, let $\K_d$ be the kernel of $H$ and $\Pi_d$
its orthogonal projection. The kernel consists of $f$ times the symmetric
homogeneous polynomials of degree $d$, as shown in
Section~\ref{normalization}. Set $\K_d=0$ for $d<0$.
Write $\Pi$ for the blockwise projection onto the kernels.
We now fix the Gaussian scale to one. In $T_{ab}$ the letters
$a,b$ denote nonnegative integer indices. Set
\[
 T_{ab}=k^{-(a+b)/2}\sum_{i=1}^n z_i^a\partial_i^b,\qquad
 A_{ab}=\Pi T_{ab}\Pi,\qquad \mu_b=\ip{f}{T_{bb}f}.
\]
We have $T_{ab}^*=T_{ba}$ on polynomial blocks by the monomial norms.
For $p\ge1$, $M_p=A_{p0}$ acts on the kernel by multiplication by
$S_p=\sum_i(z_i/\sqrt{k})^p$.
The mode indices and excess degree stay fixed as $n$ grows.

\begin{theorem}\label{main}
Assume \eqref{sg}. For every fixed $d\ge0$, in operator norm
from $\K_d$ to $\K_{d+a-b}$,
\begin{equation}
 A_{ab}=
 \begin{cases}
 M_{a-b}+O(n^{-1}) & a>b,\\
 \mu_b I+O(n^{-1}) & a=b,\\
 M_{b-a}^*+O(n^{-1}) & a<b,
 \end{cases}
 \qquad \mu_b=\dfrac{n}{b+1}+O(1).
 \label{normal}
\end{equation}
Under the same hypothesis all the conclusions of
Theorem~\ref{prop:edge-rates} follow without a fluctuation theorem.
\end{theorem}

The diagonal in \eqref{normal} uses the exact $\mu_b$. For instance,
$\mu_1=D_n/k=(n-1)/2$, so replacing it by $n/2$ incurs an error of $1/2$.

\paragraph{Two proofs.}
Section~\ref{operators} proves Theorem~\ref{main}. We control the
component that leaves the kernel under $T_{ab}$, derive an exact
recursion for diagonal moments, and commute the compressed operators
through products of power sums. This argument uses \eqref{sg}
even above $D_n$. Section~\ref{proof} proves
Theorem~\ref{prop:edge-rates} with \eqref{gap} and the boundary
fluctuation estimates of \cite{lsfluct}. Its key term is an inner
product of two vectors below $D_n$, each of norm $O(n^{-1/2})$.
Proposition~\ref{prop:second-edge} gives explicit constants at depth
two. The position estimates in Sections~\ref{sec:center-mass}
and~\ref{outer} require neither gap bound.

The operator estimate \eqref{normal} and recursion \eqref{radial}
are additions to \cite{v1}. Section~\ref{formal} distinguishes the
formal results from the estimates proved on paper.

\section{Coefficient extraction and the limiting law}
\label{sec:fixed-edge}
Return temporarily to general $m$ and $a$. The outermost occupation is
\[
 p_{n,k}=(n+1)\frac{\pi k!}{a^{k+1}}\frac{Z_n}{Z_{n+1}}>0 .
\]
For every fixed integer $\ell\ge0$,
\begin{equation}
 \lim_{n\to\infty}\frac{p_{n,k-\ell}}{p_{n,k}}
       =\binom{m+\ell-1}{\ell}.
 \label{eq:fixed-edge-ratio}
\end{equation}
For odd $m$ this is the fixed-depth limit of the prediction of
Mitra and MacDonald \cite[preprint, Eq.~(10)]{mitramac}. Their Eq.~(8)
gives the ratio $m$ at $\ell=1$ exactly at finite $n$.
We deduce \eqref{eq:fixed-edge-ratio} from the macroscopic boundary
fluctuation theorem of Lebl\'e and Serfaty \cite[preprint, Theorem~1, Eq.~(1.15) and Section~4.4]{lsfluct}.
It concerns fixed depth as $n$ increases. The mesoscopic regime
$\ell\to\infty$ requires additional estimates.

\subsection{The finite identity}\label{finiteid}
In the $n$-particle expectation set $w_j=z_j/\sqrt{k/a}$ and
$S_q=\sum_{j=1}^n w_j^q$. Define
\[
 Q_\ell=[s^\ell]\prod_{j=1}^n(1-s w_j)^m
   =[s^\ell]\exp\!\left(-m\sum_{q=1}^{\ell}S_qs^q/q\right).
\]
In the $(n+1)$-particle polynomial expand its first variable as
$\prod_{j=1}^n(z_0-z_j)^m$. The coefficient of $z_0^{k-\ell}$
is $(k/a)^{\ell/2}Q_\ell$ times the $n$-particle polynomial.
The squared one-variable Gaussian monomial norm is $\pi j!/a^{j+1}$.
Dividing the two occupation integrals therefore gives, for $0\le\ell\le k$,
\begin{equation}
 \frac{p_{n,k-\ell}}{p_{n,k}}
 =\frac{k^\ell(k-\ell)!}{k!}\,\mathbb E_n|Q_\ell|^2 .
 \label{eq:fixed-edge-identity}
\end{equation}
The prefactor tends to one for fixed $\ell$.

\subsection{Boundary fluctuations and moments}\label{boundary}
This step gives the limit for general $m$ and the moment bounds
needed in Section~\ref{proof}. For $m=3$, Section~\ref{operators}
uses only the finite identity and the Gaussian coefficient calculation.
The $w_j$ have the Coulomb-gas law with potential $V(w)=|w|^2$,
inverse temperature $\beta=2m$, and equilibrium density
$\pi^{-1}\mathbf 1_{\{|w|\le1\}}$. Fix $d$ and choose a smooth
radial compactly supported cutoff equal to one on $|w|\le1+\eta$
for a fixed $\eta>0$. The quadratic potential is smooth and confining,
with $\Delta V=4$ and a connected equilibrium disk with smooth
boundary. Outside the unit disk the excess potential is
$(r^2-1)/2-\log r>0$, so there are no extra contact points. The
cutoff tests are smooth and compactly supported. Apply the macroscopic boundary CLT to all
real linear combinations of the first $d$ cutoff power sums.
Their equilibrium integrals vanish. Inside the disk the harmonic
modes have radial factor $r^q$, and the bounded exterior harmonic
extensions have factor $r^{-q}$. The Dirichlet energies of the real
and imaginary parts are each $2\pi q$ on the whole plane. Distinct
modes and the sine and cosine of a given mode are mutually orthogonal
for the Dirichlet form. The variance formula
$\int|\nabla \xi^\Sigma|^2/(2\pi\beta)$ thus gives independent
circular complex Gaussians $G_q$ with
$\mathbb E|G_q|^2=q/m$. The limiting mean vector vanishes by rotational symmetry.
The Laplace-transform convergence in the cited proof at both signs
of each fixed real test bounds its exponential moment of absolute
value for a fixed positive parameter. H\"older's inequality then
gives uniform integrability of every fixed product of cutoff modes.

The cutoff may be removed in every fixed $L^p$, $1\le p<\infty$.
After integrating the angle of one labelled coordinate, $k|w_1|^2$
has a convex mixture of gamma laws of shapes $j+1$, rate one,
with $0\le j\le m(n-1)$. Indeed the polynomial in that coordinate
has this maximum degree and angular integration kills all unequal
powers. Since $j+1\le k$, the exponential moment at $t\in(0,1)$
is bounded by $(1-t)^{-k}$. Taking $t$ small at the fixed threshold
$k(1+\eta)^2$ gives $\mathbb P(|w_1|>1+\eta)\le e^{-c_\eta k}$.
The same gamma integrals bound all fixed moments of $|w_1|$
uniformly. By Cauchy--Schwarz and the triangle inequality in $L^p$,
discarding the cutoff from $S_q$ costs at most $C n e^{-c k}$
for each fixed $p,q$. Thus the joint convergence to $(G_1,\dots,G_d)$
holds with all polynomial moments. In particular, for nonnegative
integer multi-indices $u,v$ of finite support,
\[
 \lim_{n\to\infty}\mathbb E_n
   \prod_q S_q^{u_q}\overline{S_q}^{\,v_q}
   =\mathbf{1}_{\{u=v\}}\prod_q u_q!\,(q/m)^{u_q}.
\]
This gives the leading inner products of fixed power-sum edge states
in this planar Laughlin model. The more general conformal-field-theory
prediction and its screening hypothesis are discussed by Dubail,
Read and Rezayi \cite{drr}.

\paragraph{Gaussian coefficient.}
For independent circular Gaussians of variance $q/m$, the expectation
of the product of the two formal
generating functions for $Q_\ell(G)$ and its conjugate is, coefficientwise,
\[
 \exp\!\left(m\sum_{q\ge1}(s\bar t)^q/q\right)=(1-s\bar t)^{-m}.
\]
In each fixed bidegree only finitely many Gaussian moments enter.
The coefficient of $(s\bar t)^\ell$ is the right-hand side of
\eqref{eq:fixed-edge-ratio}. This proves the asserted limit.

In particular $Q_1=-m S_1$. An orthogonal change of coordinates
separates $n^{-1/2}\sum z_i$ as a Gaussian of variance $1/a$,
since $\Delta_n$ is independent of the common translation.
Hence $\E_n|S_1|^2=1/m$ exactly, giving the adjacent ratio above.

\section{Pair projections and depth two}\label{normalization}
\subsection{Pair normalization}
In a normalized exterior product, $c(u)$ denotes contraction by
the orbital $u$. Its norm is at most $\|u\|$, as seen by expanding
in an orthonormal basis beginning with $u/\|u\|$ for $u\ne0$.
For a normalized pair $\chi=\sum_{i<j}b_{ij}e_i\wedge e_j$ put
$A_\chi=\sum_{i<j}\bar b_{ij}c(e_j)c(e_i)$. Its squared norm on a
state is the quadratic form of the sum over particle pairs of
$|\chi\rangle\langle\chi|$. Indeed, partial inner product with
$\chi$ in the first two variables on a normalized Slater determinant
gives $A_\chi/\sqrt{\binom n2}$ applied to that determinant.
Expansion of the determinant in the first two variables gives this
factor from $2(n-2)!/n!$ under the square root. All labelled pairs
have the same squared norm by antisymmetry. Linearity and density
give the result for general states.

Corollary~7.1 of \cite{gap} gives \eqref{sg} with
$\gamma_*=0.04616733319001$. With $a=1$ and $i<j$, the coefficient
of $e_i\wedge e_j$ along $e_p(s)e_1(t)$, when $i+j=p+1$, is
\[
 (i-j)\sqrt{\frac{p!}{2^p i!\,j!}} .
\]
Indeed the coefficient of $t$ in
$(s+t)^i(s-t)^j-(s+t)^j(s-t)^i$ is $2(i-j)s^p$.
The normalized wedge, the factors of $\sqrt2$ from the change of
variables, and the monomial norms give the displayed number. It
vanishes off the indicated diagonal. Dilating $z$ by $\sqrt a$
preserves these matrix coefficients. The Lean definition of \texttt{planarCoefficient} in \cite{gap} uses half the
displayed number for each ordered pair $(i,j)$. Interchanging $i,j$
negates both the coefficient and the annihilator product, so their
sum is the normalized unordered coefficient.

In total homogeneous degree $L$ the Slater basis is indexed by
$n$-element subsets of $\{0,\ldots,L\}$ with index sum $L$.
Contracting a pair with $e_p(s)e_1(t)$ applies precisely the signed
ordered-pair annihilator matrix above, by removal of the two occupied
orbitals. The pair Hamiltonian is the sum of the adjoint products of
these matrices. There is no loss from this angular cutoff on the
degree-$L$ block. An annihilated pair has index sum at most $L$
and a recreated pair has the same sum. Applying the external gap
inequality to a state with only this homogeneous block nonzero
yields $H^2\ge\gamma_* H$ for $H=H^{(1)}$ on that block.

In a homogeneous zero mode all the pair projections vanish, since
their individual quadratic forms are nonnegative. For each pair,
exchange antisymmetry makes its polynomial odd in $t$. The
projection onto relative degree one extracts its entire coefficient
of $t$, by orthogonality of the Gaussian monomials, including in
the other variables. The zero-mode polynomial is consequently
divisible by $(z_i-z_j)^3$ for each $i<j$. These distinct linear
polynomials are nonassociate primes in the complex polynomial ring,
so their cubes divide it jointly. The quotient by $\Delta_n^3$ is symmetric, as both dividend and
divisor are antisymmetric. Conversely every symmetric polynomial times
$\Delta_n^3$ has all these pair projections zero. This identifies the
spaces $\K_d$ used in Section~\ref{operators}.
Thus the finite matrix on $L<D_n$ has no kernel. Its eigenvalues
satisfy $\lambda^2\ge\gamma_*\lambda$, so each is at least
$\gamma_*$. This gives \eqref{gap} with $\gamma=\gamma_*$.
For $n=1$ there is no nonnegative degree below $D_n$, and $H=0$.

\subsection{A uniform pair bound}

\begin{lemma}\label{frame}
For odd $q\ge1$ and every antisymmetric $g$,
$\ip{g}{H^{(q)} g}\le(q+1)n\norm{g}^2$.
\end{lemma}
\begin{proof}
The magnetic translates
\[
 u_{j,w}(z)=e^{\bar w z-|w|^2/2}(z-w)^j/\sqrt{j!}
\]
are orthonormal in $j$ at each $w$ by a Gaussian translation. For each
fixed $j$ they resolve the identity with measure $d^2w/\pi$. To verify
this, the squared overlap with $u_{0,x}$ equals
$e^{-|x-w|^2}|x-w|^{2j}/j!$ by Gaussian evaluation and integrates to
one. For the unnormalized coherent vectors $e^{\bar x z}$, the integrated
kernel is analytic in one parameter and conjugate analytic in the other,
by Gaussian domination on compact parameter sets. Equality on the
diagonal determines its full series in $x,\bar x$. This gives the
identity on the dense span of coherent vectors, hence by isometry on
its closure. The extended analysis map agrees almost everywhere with
the stated overlaps by an almost everywhere convergent subsequence.

The normalized pair $u_{0,\sqrt2 w}(s)e_q(t)$ is a sum of
$u_{j,w}\wedge u_{q-j,w}$ for $0\le j\le(q-1)/2$, with squared
coefficients summing to one. Expand $t^q$ and translate both variables
to see this. Its rank-one projectors integrate to the relative
degree-$q$ projection against $2d^2w/\pi$. Using the two-body
normalization above, Cauchy--Schwarz on the coefficients and contraction
of the second annihilator, then the one-body identity, give
\[
 \ip{g}{H^{(q)} g}\le2\sum_{j=0}^{(q-1)/2}
 \int\norm{c(u_{j,w})g}^2\,\frac{d^2w}{\pi}=(q+1)n\norm{g}^2 .\qedhere
\]

\end{proof}

\subsection{A finite identity}

Set $k=mn\ge2$. Rescale the $n$-particle Bargmann variables so that
the Gaussian weight is $e^{-\sum|z_i|^2}$. With $F=\Delta_n^m$ and
the Bargmann norm in these variables put
\[
 \mathcal D_{n,m}=\frac{\|D F\|^2}{\|F\|^2},\qquad
 D=\sum_{i=1}^n\partial_{z_i}^2 .
\]
One has the exact identity
\begin{equation}
 \frac{p_{n,k-2}}{p_{n,k}}
 =\binom{m+1}{2}-\frac{m(m-1)}{k-1}
             +\frac{m\,\mathcal D_{n,m}}{4n(k-1)} .
 \label{eq:quadrupole-edge}
\end{equation}
The first two terms give a lower bound for
every positive integer $m$. For odd $m>1$ the lowering operator in
this formula prepares the known neutral quadrupole excitation of Yang
\cite[preprint, Eq.~(11)]{yang}. Here its squared norm occurs in an orbital
occupation of a droplet with one additional particle.

Indeed let $K=\sum_i z_i^2$, $S_1=\sum z_i/\sqrt{k}$ and $S_2=K/k$.
Since $K^*=D$ and $[D,K]=4\sum_i z_i\partial_{z_i}+2n$,
\[
 \mathbb E_n |S_2|^2
 =\frac{4\deg F+2n+\mathcal D_{n,m}}{k^2},\qquad
 \deg F=mn(n-1)/2 .
\]
The centred coordinates are independent of $S_1$, a circular
Gaussian of variance $1/m$. Writing $S_2$ as its centred part
plus $S_1^2/n$ gives
$\mathbb E|S_1|^4=2/m^2$ and
$\mathbb E(S_1^2\overline{S_2})=2/(m^2 n)$.
Insert these values in $Q_2=(m^2 S_1^2-m S_2)/2$ and use
\eqref{eq:fixed-edge-identity}. This proves \eqref{eq:quadrupole-edge}.

\begin{proposition}\label{prop:second-edge}
For $m=3$, assume \eqref{gap}. Then for $n\ge1$,
\[
 6-\frac{6}{3n-1}\ \le\ \frac{p_{n,3n-2}}{p_{n,3n}}\
     \le\ 6+\frac{18/\gamma-6}{3n-1}.
\]
Thus the limiting ratio $6$ at depth two has error $O(1/n)$.
\end{proposition}

\begin{proof}
Use the normalized $n$-particle polynomial $f=F/\|F\|$ in the
lowest level. For $n\ge2$ the vector $Df$ has total degree two
below the minimum zero-mode degree when nonzero. For each
pair use $t=(z_i-z_j)/\sqrt2$ and $s=(z_i+z_j)/\sqrt2$. Then
$D=\partial_t^2+\partial_s^2+\sum_{l\ne i,j}\partial_l^2$ and
$f$ has no relative degrees below three. Only $\partial_t^2$ acting
on the degree-three component can give relative degree one.
On normalized monomials it has coefficient $\sqrt{6}$. Therefore
\[
 \gamma\,\|Df\|^2\le\langle Df,H^{(1)}Df\rangle
        =6\langle f,H^{(3)}f\rangle .
\]
The gap is applied here just to a finite homogeneous block, using
the Slater normalization given above.

Applying Lemma~\ref{frame} with $q=3$ yields
$\ip{f}{H^{(3)}f}\le4n$.
Hence $\mathcal D_{n,3}\le24n/\gamma$. For $n=1$, $DF=0$ directly.
Equation~\eqref{eq:quadrupole-edge} gives both bounds.
\end{proof}

For $m=3$ the finite identity yields the following illustrative values.
The second column checks the indexing of the depth convention.
\begin{center}
\begin{tabular}{c|c|c}
Particles $n+1$ & $p_{n,3n-1}/p_{n,3n}$ & $p_{n,3n-2}/p_{n,3n}$\\ \hline
2 & 3 & $3$\\
3 & 3 & $21/4$\\
4 & 3 & $339/62$\\
5 & 3 & $21891/3883$
\end{tabular}
\end{center}
These values can be computed by expanding $\Delta_{n+1}^3$ and
weighting each squared coefficient by the product of the factorials
of its exponents. Orthogonality removes all cross terms.
We make no assumption on the limiting value of $\mathcal D_{n,3}/n$.

\section{Edge operators from the planar gap}\label{operators}
Throughout this section $m=3$, the Gaussian scale is one and
$k=3n$. The next lemma controls how the one-particle differential
sums couple the zero modes to their orthogonal complement.
\subsection{The component orthogonal to the kernel}

\begin{lemma}\label{leak}
Under \eqref{sg}, for $g\in\K_d$ with $d\ge0$ fixed, one has
\[
 \norm{T_{ab}g}\le Cn\norm{g},\qquad
 \norm{(I-\Pi)T_{ab}g}\le C n^{-1/2}\norm{g}.
\]
Here and below constants may depend on $\gamma$ and the fixed indices.
\end{lemma}
\begin{proof}
Each variable in $g$ has degree at most $3(n-1)+d$. On this range
$k^{-(a+b)/2}z_i^a\partial_i^b$ has bounded norm by the factorial
monomial norms, giving the first assertion. For a fixed pair, spectator
terms vanish after $P_{ij}^{(1)}$. Before the factor $k^{-(a+b)/2}$
the two other terms have expansion
\[
 2^{1-(a+b)/2}\!\!\!
 \sum_{\substack{0\le u\le a,\ 0\le v\le b\\u+v\ {\rm even}}}
 \binom au\binom bv s^{a-u}t^u\partial_s^{b-v}\partial_t^v .
\]
For relative output degree one the input degree must be
$q=1+v-u$. The derivative requires $u\le1$, and $q\ge3$ is odd because
$g\in\K_d$. In particular $u+v\ge2$. The relative operator on this
component has fixed norm. The centre variable has degree at most
$6(n-1)+2d$ before differentiation, giving norm at most
$C n^{(a+b-u-v)/2}$ for the centre operator. Squaring, summing over
pairs, and using Cauchy--Schwarz in the fixed list of surviving indices
gives
\[
 \ip{T_{ab}g}{H T_{ab}g}
 \le C\sum_{u,v} n^{-(u+v)} \ip{g}{H^{(1+v-u)}g}
 \le C n^{-1}\norm{g}^2
\]
by Lemma~\ref{frame}, with the sum restricted as above. In fact
each term is at most $C n^{1-u-v}\norm{g}^2$ and $u+v\ge2$.
The spectral theorem on the output block gives $H\ge\gamma(I-\Pi)$
by \eqref{sg}. If the output degree is negative the vector is zero.
\end{proof}

\subsection{An exact radial recursion}
Set $h_r=(r+1)\mu_r/n$. The following identity holds for every
$n\ge1$ and $r\ge0$, without a gap assumption.
\begin{equation}
 h_{r+1}=\left(1-\frac{r+3}{3n}\right)h_r
             -3\ip{T_{r,r+1}f}{T_{1,2}f},\qquad h_0=1 .
 \label{radial}
\end{equation}
Indeed the product rule gives
\[
 [T_{1,2},T_{r+1,r}]
 =\frac{r+2}{k}T_{r+1,r+1}
    +\frac{r(r+1)}{k^2}T_{rr}.
\]
Translation invariance yields $T_{0,1}f=0$, while
\[
 \sum_i z_i^2\partial_i f
 =3\sum_{i<j}\frac{z_i^2-z_j^2}{z_i-z_j} f
 =3(n-1)\sum_i z_i f .
\]
This equality extends through collisions as a polynomial identity.
Consequently $T_{2,1}f=(1-1/n)S_1f$ and
$\ip{S_1 f}{T_{r+1,r}f}=(r+1)\mu_r/k$ by commuting $T_{0,1}$
through $T_{r+1,r}$. Taking the expectation of the displayed
commutator gives
\[
 \frac{h_{r+1}}3+\frac{r h_r}{9n}
   =(1-1/n)\frac{h_r}{3}-\ip{T_{r,r+1}f}{T_{1,2}f},
\]
which proves \eqref{radial}. Both vectors in the last inner product have degree $D_n-1$ when nonzero. Since $\K_{-1}=0$, Lemma~\ref{leak} bounds each
norm by $O(n^{-1/2})$. Induction for fixed $r$ now gives
$h_r=1+O_r(n^{-1})$ and hence $\mu_r=n/(r+1)+O_r(1)$.

\subsection{Compressed commutators}
On each fixed input block we have
\begin{equation}
 [A_{ab},A_{cu}]=\frac{bc-au}{k}\,A_{a+c-1,b+u-1}+O(n^{-1}).
 \label{bracket}
\end{equation}
A term with negative index is omitted, since its coefficient is zero.
For the uncompressed operators the product rule cancels the zero-order
term, gives the term shown from a single derivative, and for $j\ge2$ gives
\[
 k^{-j}\left[\binom bj c^{\underline j}-\binom uj a^{\underline j}\right]
 T_{a+c-j,b+u-j}
\]
with falling factorials, omitting impossible indices.
Terms in different variables commute. The first estimate of
Lemma~\ref{leak} bounds this remainder by $O(n^{-1})$.
For the difference introduced by compression, each omitted product,
for example $\Pi T_{ab}(I-\Pi)T_{cu}\Pi$, has norm $O(n^{-1})$.
In its matrix elements between unit vectors $x,y$ of the output and input
kernels, apply the second estimate of Lemma~\ref{leak} to
$(I-\Pi)T_{ba}x$ and $(I-\Pi)T_{cu}y$. This proves \eqref{bracket}
without a bound on the intervening operator on high-energy vectors.

\paragraph{Off-diagonal terms.}
Every commutator in \eqref{bracket} is bounded by $O(1)$.
If $B=A_{ab}$ increases the degree by $s=a-b>0$, then
\[
 \norm{Bg}^2=\norm{B^*g}^2+\ip{g}{[B^*,B]g}
 \le\big(\norm{B|_{\K_{d-s}}}^2+C_d\big)\norm{g}^2
 \qquad(g\in\K_d).
\]
The first norm on the right is zero for $d<s$. Induction in $d$
and then adjointness give $\norm{A_{ab}|_{\K_d}}=O(1)$ whenever
$a\ne b$. In particular products of a fixed number of $M_p$ are
uniformly bounded between the corresponding fixed blocks.

\paragraph{Diagonal terms on words.}
A word vector means $v=M_{q_1}\cdots M_{q_j}f$ with all $q_i>0$.
The initial bound just proved gives $\norm{v}=O(1)$. Equation
\eqref{bracket} yields $[A_{bb},M_q]=O(1/n)$, since the leading
operator there has positive degree shift $q$ or its coefficient
vanishes. Commuting through a fixed word and using
$\K_0=\CC f$ gives
\begin{equation}
 (A_{bb}-\mu_b I)v=O(n^{-1})
 \label{word}
\end{equation}
in vector norm. No bound on the inverse of a word Gram matrix has
been used.

\paragraph{Wick recursion.}
With $M_p^*=A_{0p}$ on the kernels, \eqref{bracket} gives
\[
 [M_p^*,M_q]v=\frac{pq}{k}A_{q-1,p-1}v+O(n^{-1})
 =\mathbf1_{\{p=q\}}\frac p3 v+O(n^{-1}).
\]
The last equality uses the off-diagonal bound if $p\ne q$, and
\eqref{word} with $\mu_{p-1}=n/p+O(1)$ otherwise.
Commuting $M_p^*$ to the right until it kills $f$ now yields
\[
 M_p^* M_{q_1}\cdots M_{q_j}f
 =\frac p3\sum_{i:q_i=p}\ \prod_{l\ne i}M_{q_l} f + O(n^{-1}).
\]
All preceding factors in each error term are uniformly bounded on
the relevant blocks. Pair with another fixed word and induct on its
length. The empty-word pairing is one against itself and zero against
positive degree. Independent circular Gaussians satisfy this same
recursion without the error, since their scalar moments are
$\E[\bar G_p^aG_p^b]=\mathbf1_{\{a=b\}}a!(p/3)^a$. Finite linearity
proves \eqref{wick}.

\paragraph{From words to operators.}
For $n\ge d$, take one word for each partition of $d$. They span
$\K_d$ since Newton's identities express the elementary symmetric
functions through the power sums. Their Gram matrix tends by
\eqref{wick} to a diagonal matrix with strictly positive entries.
Thus for all sufficiently large $n$ the coefficient norm of a unit
vector in this basis is uniformly bounded. In particular \eqref{word}
now gives the diagonal estimate in \eqref{normal} in operator norm.

For $a>b$ put $p=a-b$ and $R=A_{ab}-M_p$. We first bound $Rf\in\K_p$.
For each $1\le q\le p$, both $[M_q^*,A_{ab}]f$ and
$[M_q^*,M_p]f$ have leading term $\mathbf1_{\{q=p\}}(p/3)f$ with
error $O(n^{-1})$. Indeed the former has first term
$(qa/k)A_{a-1,b+q-1}f$, and at $q=p$ one has
$\mu_{a-1}=n/a+O(1)$. Since $M_q^*f=0$, subtraction gives $M_q^*Rf=O(n^{-1})$.
For a word $M_q v$ of degree $p$ the preceding bound gives
$|\ip{M_qv}{Rf}|=|\ip{v}{M_q^*Rf}|\le C n^{-1}$, since
$\norm{v}$ is bounded. The Gram lower bound yields
$\norm{Rf}=O(n^{-1})$. Finally $[R,M_q]=O(n^{-1})$ by
\eqref{bracket} and the positive shift $p+q$. Commuting $R$ to the
right through each word gives the same bound on each fixed block by
the Gram lower bound. Taking adjoints handles $a<b$.

\paragraph{The remaining conclusions.}
Lemma~\ref{leak} gives $\norm{L_p f}=O(n^{-1/2})$ since
$L_p=T_{0p}$ and $\K_{-p}=0$. Taking $P=Q=S_p$ in \eqref{wick}
gives the variance estimate. Finally the coefficient $Q_\ell$
of Section~\ref{finiteid} is a fixed polynomial for fixed $\ell$.
By \eqref{wick}, $\norm{Q_\ell f}^2$ agrees up to $O_\ell(n^{-1})$
with the coefficient of $(s\bar t)^\ell$ in
$\exp(3\sum_{p\ge1}(s\bar t)^p/p)=(1-s\bar t)^{-3}$.
Equation~\eqref{eq:fixed-edge-identity} now gives the claimed ratio,
as its prefactor is $\prod_{j=0}^{\ell-1}(1-j/k)^{-1}=1+O_\ell(n^{-1})$.
This completes the proof of Theorem~\ref{main}.

\section{A second proof using boundary fluctuations}\label{proof}
We now work under \eqref{gap} alone as our spectral hypothesis.
The only probabilistic input beyond finite identities and Gaussian
integration is the moment control in Section~\ref{boundary}.
We use the pair bound of Lemma~\ref{frame}, which does not require
a spectral gap. The operator $M_Q$ below denotes multiplication by
$Q(S)$ on the full polynomial space. Its adjoint is taken before
any projection to the zero modes.
\begin{proof}[Proof of Theorem~\ref{prop:edge-rates}]
\emph{The first lowered vector.} For a fixed pair write $s,t$ for its centre and relative coordinate.
The contribution of its two derivatives to $\sum_i\partial_i^p$ is
\[
 2^{1-p/2}\sum_{\substack{0\le r\le p\\r\ {\rm even}}}
          \binom pr\partial_s^{p-r}\partial_t^r .
\]
When projecting onto relative degree one, the spectator terms and
the $r=0$ term vanish on $f$. Each remaining term uses only the
relative component $P_{ij}^{(r+1)}f$. The $t$-derivative then has
norm factor $\sqrt{(r+1)!}$. The degree in $s$ before differentiation
is at most $6(n-1)$, because each of the original two variables has
degree at most $3(n-1)$. The squared derivative norm in $s$ is
bounded by $(6n)^{p-r}$ times the original squared norm. Applying
Cauchy--Schwarz in this fixed finite sum and summing over pairs gives
\[
 \langle L_p f,H^{(1)}L_p f\rangle
 \le C_p k^{-p}\sum_{\substack{2\le r\le p\\r\ {\rm even}}}
         n^{p-r}\langle f,H^{(r+1)}f\rangle
 \le C_p/n .
\]
For $p=1$ the sum is empty and $L_1f=0$ by translation invariance.
For $p>0$ the state $L_p f$ lies below the minimum zero-mode
degree whenever it is nonzero. The gap gives the claimed norm bound.

\newpage
\emph{An exact integration by parts.}
View $Q(S)$ as a polynomial in $w_i=z_i/\sqrt{k}$. Integrating $\partial_{z_i}^p$
by parts in the Bargmann Gaussian yields the exact formula
\begin{align}
 \mathbb E_n[\bar P\,\bar S_p Q]
 &=\langle Pf,Q L_p f\rangle\notag\\
 &\quad+\sum_{j=1}^p(-1)^{j+1}\binom pj k^{-j}
   \mathbb E_n\left[\bar P
       \sum_i\bar w_i^{\,p-j}\partial_{w_i}^j Q\right].
\label{eq:ibp}\end{align}
To see the signs and scales, start with
$k^{-p/2}\int\overline{Pf}\,Q\,\partial_{z_i}^p f\,d\mu$,
where $\mu$ is the product Bargmann measure. Move the derivatives
to the other factors. They kill $\overline{Pf}$ and give
$k^{-j/2}\partial_{w_i}^j Q$ when $j$ of them hit $Q$.
The others give $(-\sqrt{k}\,\bar w_i)^{p-j}$ from the Gaussian.
Including $(-1)^p$ from integration by parts leaves $(-1)^j k^{-j}$.
The term with $j=0$, summed over $i$, is the left side of
\eqref{eq:ibp}. Moving all positive $j$ to the other side gives the
formula. The boundary integrals vanish by Gaussian decay.

\emph{The second lowering estimate.}
We bound the first term by a second application of the gap.
Assume $P,Q$ are homogeneous for the grading $\deg S_a=a$.
We may restrict to $\deg Q-\deg P=p$. Otherwise simultaneous rotation
makes the left side of \eqref{eq:ibp} and its Gaussian counterpart
both vanish.
Write $M_Q$ for multiplication by $Q(S)$. If nonzero, $M_Q^*(Pf)$ lies in the antisymmetric homogeneous
sector of degree $\deg(\Delta_n^3)-p$, below every zero mode.
We claim that
\[
  \langle M_Q^*(Pf),H^{(1)}M_Q^*(Pf)\rangle=O_{P,Q}(n^{-1}).
\]
For each pair $i,j$ write the polynomial symbol as
\[
 Q(S)=\sum_{\substack{r\ge0\\r\ {\rm even}}}
       (t/\sqrt k)^r B_{ij,r}.
\]
Each $B_{ij,r}$ is a fixed polynomial in $s/\sqrt k$ and the
spectator power sums only. This follows by expanding the two
terms $2^{-a/2}[(s+t)^a+(s-t)^a]/k^{a/2}$ in each $S_a$.
Consequently $B_{ij,r}$ and its adjoint commute with projections
in $t$. The $r=0$ term contributes zero to relative degree one
because $Pf$ vanishes to order at least three at $t=0$.
On the relative component of degree $r+1$ the adjoint of
multiplication by $t^r$ has norm factor $\sqrt{(r+1)!}$.
In the full Bargmann space $M_Q^*$ preserves antisymmetry because
$Q$ is symmetric. We can therefore take the adjoints of the individual
terms before restricting the result to this subspace.
For a holomorphic polynomial $g$ the inequality
$\|M_B^*g\|\le\||B|g\|$ follows by orthogonal Bargmann
projection of $\bar B g$. Apply this inequality to the degree-$(r+1)$ component of $Pf$
in the remaining variables. Since $B_{ij,r}$ is independent of $t$,
multiplication by $B_{ij,r}$ can be placed inside that projection.
A finite Cauchy--Schwarz bound gives
\[
 \sum_{i<j}\|P^{(1)}_{ij}M_Q^*(Pf)\|^2
 \le C_Q\sum_{\substack{r\ge2\\r\ {\rm even}}}
   k^{-r}\sum_{i<j}\|P^{(r+1)}_{ij}(B_{ij,r}Pf)\|^2 ,
\]
where $r$ ranges up to $\deg Q$.

For fixed $r$ the inner sum is $O_{P,Q}(n)$. To see this, express
each spectator power sum in $B_{ij,r}$ as the full $S_a$ minus the
two pair monomials. This rewrites $B_{ij,r}$ as a fixed finite sum of
$(s/\sqrt k)^a(t/\sqrt k)^b G(S)$ with $b$ even and each $G$
a symmetric polynomial independent of the pair labels. Set $q=r+1$.
The degree-$q$ projection kills the term when $b>q$. Otherwise it
extracts the degree-$(q-b)$ part of $GPf$ and multiplies it by
$(s/\sqrt k)^a(t/\sqrt k)^b$.
The relative factor has norm $\sqrt{q!/(q-b)!}\,k^{-b/2}$.
On the vectors in question, the pair-centre degree is bounded by
$6(n-1)+\deg(GP)$, from the individual degrees of the two original
coordinates. Thus multiplication by $(s/\sqrt k)^a$ has squared
norm cost at most $k^{-a}(6(n-1)+\deg(GP)+a)^a$ by the monomial norms. This is $O(1)$. Summing squared norms
over labels is now bounded by a fixed sum of terms
\[
 C\langle GPf,H^{(q-b)}GPf\rangle
 \le C(q-b+1)n\|GPf\|^2=O_{P,Q}(n),
\]
using Lemma~\ref{frame} and the uniform polynomial
moments of Section~\ref{sec:fixed-edge}. As $k=3n$ and $r\ge2$,
this proves the claim. Coercivity below the minimum zero-mode
degree then gives $\|M_Q^*(Pf)\|=O_{P,Q}(n^{-1/2})$. In particular,
\[
 |\langle Pf,Q L_p f\rangle|
 \le \|M_Q^*(Pf)\|\,\|L_p f\|=O_{P,Q,p}(n^{-1}).
\]

\emph{The centred statistic and higher derivatives.}
It suffices to take $Q=\prod_{\alpha=1}^h S_{q_\alpha}$ and write
$Q_{\widehat\alpha}$ for this product with its $\alpha$th factor
removed. For any fixed nonnegative $u,v$, the smooth macroscopic
linear statistic satisfies
\[
 \left\|\sum_i \bar w_i^{u}w_i^{v}
       -\frac{n\mathbf{1}_{\{u=v\}}}{u+1}\right\|_{L^2}=O_{u,v}(1).
\]
This follows by applying the boundary fluctuation theorem of
\cite{lsfluct} to the real and imaginary parts with a smooth cutoff.
The uniform disk equilibrium integral gives the displayed centering.
The cutoff error in $L^2$ is exponentially small by the one-coordinate
gamma bound above. Only bounded moments of the centred statistic
are used. In particular a nonzero limiting mean for a nonharmonic
test is harmless. The bounds follow from both signs of the Laplace
transform as in Section~\ref{sec:fixed-edge}.
The $j=1$ term is consequently
\[
   \frac p3\sum_{\alpha:q_\alpha=p}
             \mathbb E_n[\bar P Q_{\widehat\alpha}]
               +O_{P,Q,p}(n^{-1}).
\]
Indeed the derivative supplies $q_\alpha w_i^{q_\alpha-1}$ and the
centred empirical sum is paired with $\bar P Q_{\widehat\alpha}$ by
Cauchy--Schwarz. When $q_\alpha=p$, the corresponding deterministic
coefficient is $(p/k)p(n/p)=p/3$.

For clarity, write
\[
 T_{uv}(P,R)=\E_n\!\left[\bar P R\sum_i\bar w_i^u w_i^v\right].
\]
The preceding $L^2$ bound, with the uniform moments of $P$ and $R$,
gives
\begin{equation}
 T_{uv}(P,R)=\frac{n\,\mathbf{1}_{\{u=v\}}}{u+1}\E_n[\bar P R]
                + O_{u,v,P,R}(1).\label{eq:centered}
\end{equation}
For every $j\ge2$, distribute $j$ derivatives over the fixed
factors of $Q$. A factor differentiated $b>0$ times contributes
$q_\alpha(q_\alpha-1)\cdots(q_\alpha-b+1) w_i^{q_\alpha-b}$
if $b\le q_\alpha$, and zero otherwise. Undifferentiated factors
form a word $R$ in the power sums. Each expectation in \eqref{eq:ibp}
is therefore a fixed finite linear combination of $T_{p-j,v}(P,R)$.
By \eqref{eq:centered} it is $O(n)$. Multiplying by $k^{-j}$ and
summing this fixed list gives $O(n^{-1})$. This argument requires
no independent higher-derivative estimate.

\emph{Closing the recursion.}
Let $U$ be a monomial, and write $M_n(U,Q)=\E_n[\bar U Q]$.
Collecting the estimates gives
\[
 M_n(S_pP,Q)=\frac p3\sum_{\alpha:q_\alpha=p}M_n(P,Q_{\widehat\alpha})
                 + O_{p,P,Q}(n^{-1}).
\]
For unequal weighted degrees, all the indicated moments vanish.
The Gaussian moments obey precisely this recursion with zero error,
by $\E[\bar G_p^a G_p^b]=\mathbf 1_{\{a=b\}}a!(p/3)^a$
and independence. The initial values $M_n(1,Q)$ are zero for
nonconstant monomials by rotation and one for the empty product.
Induction on the number of factors in $U$ accumulates only a fixed
finite sum of errors. Linearity gives the claimed polynomial result
and $U=Q=S_p$ gives the variance. Finally
\[
 \frac{k^\ell(k-\ell)!}{k!}=\prod_{r=0}^{\ell-1}(1-r/k)^{-1}
                          =1+O_\ell(n^{-1}).
\]
Equation~\eqref{eq:fixed-edge-identity} and the Gaussian coefficient
computed in Section~\ref{sec:fixed-edge} give the occupation ratio.
\end{proof}
The estimate controls the error relative to the leading Gaussian
inner products. Identifying the first correction in the expansion of
\cite{fbs} would require a finer estimate.

\section{Local effect of fixing or exciting the centre of mass}
\label{sec:center-mass}
Here no spectral gap or mixing estimate is assumed. Let $m$ be odd,
$a>0$, and $X=(z_1,\ldots,z_n)$ have the soft planar Laughlin law.
Write $\lambda=a/\pi$, $\sigma=(an)^{-1/2}$,
$W=\sqrt{a/n}\sum_i z_i$ and $Y_i=z_i-\sigma W$.
The Vandermonde is translation invariant and
$a\sum |z_i|^2=a\sum |Y_i|^2+|W|^2$.
An orthogonal change of variables gives a standard circular complex
Gaussian $W$, with density $\pi^{-1}e^{-|w|^2}$, independent of $Y$.
A local test in $D$ is a measurable function of the unlabelled
configuration restricted to $D$. We allow multiplicities.

\begin{proposition}\label{center}
For any Borel set $D$ of finite area $V$, the local position laws satisfy
\begin{equation}
 \sup_{|A|\le1,\ A\ {\rm local\ in}\ D}
 \big|\mathbb E A(Y)-\mathbb E A(X)\big|
 \le C_{\lambda V}/n .
 \label{eq:fixed-barycenter}
\end{equation}
The constant depends only on $\lambda V$. Thus the observation
window can be centred anywhere. Comparing $Y+\sigma w$ with $X$
gives $C_{\lambda V}(n^{-1}+|w|/\sqrt n)$ for the difference
of conditional and unconditioned local expectations, for the explicit
regular conditional law given $W=w$.
\end{proposition}

\begin{proof}
Write $\Psi_n$ for the normalized state and $u_x$ for the normalized
coherent orbital at $x$, represented in the scale-one Bargmann basis
by $u_{0,\sqrt a x}$. In the physical convention evaluation at $x$
is $\sqrt\lambda\langle u_x,\cdot\rangle$ by the Taylor series for
the exponential. Contraction in one coordinate contributes $\sqrt n$,
so iterated evaluation supplies precisely the ordered factorial
normalization $n!/(n-j)!$.

For $1\le j\le n$, write $\rho_j(x)$ for the ordered factorial
density at $x=(x_1,\ldots,x_j)$, and let $x+t$ mean common translation.
Evaluation gives
$\rho_j(x)=\lambda^j\|c(u_{x_j})\cdots c(u_{x_1})\Psi_n\|^2$.
In particular $\rho_j\le\lambda^j$. For fixed $x$, the function
$t\mapsto\rho_j(x+t)$ on $\mathbb R^2$ extends to an entire
function $F_x$ on $\mathbb C^2$ satisfying
\begin{equation}
  F_x(s+i v)=F_{x+s}(i v),\qquad
  |F_x(s+i v)|\le \lambda^j e^{2aj|v|^2}
  \quad(s,v\in\mathbb R^2).
  \label{eq:analytic-translate}
\end{equation}
Indeed magnetic translation by $x_l$ takes $u_t$ to $u_{x_l+t}$
up to phase for real $t$. These phases disappear from the squared
norm. In the normalized monomial basis the seed has coefficients
\[
 e^{-a(t_1^2+t_2^2)/2}
      \frac{[\sqrt a(t_1-i t_2)]^k}{\sqrt{k!}},\qquad k\ge0.
\]
This vector $U(t)$ is entire in both variables, locally in Hilbert
norm. For $t=i v$ its norm is $e^{a|v|^2}$, as is that of $U(-i v)$.
In the product of annihilators use $U(\bar t)$ to obtain a holomorphic
vector $K_x(t)$, since annihilation is conjugate linear in its orbital.
Then $\lambda^j\langle K_x(\bar t),K_x(t)\rangle$ is the required
entire continuation. The identity under real translation follows by
uniqueness from real $t$. The annihilator norm bound gives the estimate.

Let $G,G'$ be independent real two-vectors with density
$\pi^{-1}e^{-|v|^2}$. For $1\le j\le n/8$ put
$g_j(x)=\mathbb E F_x(i\sigma G')$. Its absolute value is at most
$\lambda^j/(1-2j/n)$. Also $\mathbb E g_j(x+\sigma G)=\rho_j(x)$.
Indeed $G+iG'$ is invariant under multiplication by a
common unit complex scalar, and the circular average of
$F_x(e^{it}\sigma(G+iG'))$ equals $F_x(0)$. Equation
\eqref{eq:analytic-translate} gives integrability for Fubini by
the same Gaussian estimate. The true $j$th factorial measure of
$Y$ has the same convolution with the Gaussian of common translation,
by independence of $W$. This convolution is injective on tempered
distributions. Its Fourier multiplier is
$\exp(-\sigma^2|\sum_{l=1}^j\xi_l|^2/4)$ in the angular-frequency
convention. At each finite frequency one can divide a compactly
supported smooth test by this nowhere-zero function. The actual
factorial measure is finite for each $n$, and $g_j$ is bounded.
Consequently $g_j$ is a density of that measure.

For a real unit direction $v$, Cauchy's estimate on a complex circle
of radius $(aj)^{-1/2}$ yields
\[
 \left|\frac{d^2}{dt^2}F_x(tv)\bigg|_{t=i y}\right|
  \le 2aj\,e^4\lambda^j e^{4ajy^2}.
\]
Taylor's formula on the segment from zero to $i\sigma G'$ has
vanishing averaged linear term by symmetry. Since $4j/n\le1/2$,
the Gaussian second moment with the extra exponential is bounded
by an absolute constant. Thus
\[
 |g_j(x)-\rho_j(x)|\le C(j/n)\lambda^j
       \qquad(1\le j\le n/8).
\]
At real arguments the same Cauchy circle bounds the first and
second directional derivatives by
$C\sqrt{aj}\,\lambda^j$ and $Caj\,\lambda^j$, respectively,
for every $j\le n$.

\emph{From densities to bounded tests.}
For a bounded test $A$ on configurations in $D$ let
$D_jA(x)=\sum_{S\subseteq\{1,\ldots,j\}}(-1)^{j-|S|}A(x_S)$.
Then $|D_jA|\le2^j$. On configurations of fewer than $J$ points
the subset expansion through $j=J-1$ is exact by inversion.
On a configuration of $k\ge J$ points its error is at most
$(1+3^J)\binom{k}{J}$, since $\binom{k}{j}\le\binom{k}{J}\binom{J}{j}$
for $j<J$. Take $J=\lfloor n/8\rfloor$ for $n\ge8$. Under either
law the mean of $\binom{k}{J}$ is at most $2(\lambda V)^J/J!$.
For $j<J$, integrate $D_jA/j!$ against the factorial densities.
The difference of the two truncated expansions is at most
$C n^{-1}\sum_{j\ge1}j(2\lambda V)^j/j!$.
The factorial remainder is $O_{\lambda V}(1/n)$, proving
\eqref{eq:fixed-barycenter} after increasing the constant for small $n$.
For the translated unconditioned law the full finite expansion may
be differentiated, with the preceding real derivative bounds inside
the integrals. The first and second directional derivatives of
$\mathbb E A(X+t)$ are uniformly bounded by
$C_{\lambda V}\sqrt a$ and $C_{\lambda V}a$.
Indeed summing the bounds for the $j$th integrals costs at most
a constant times $\sum_{j\ge1}j(2\lambda V)^j/j!$.
Apply \eqref{eq:fixed-barycenter} to the translated window, then
translate the unconditioned law by $\sigma w$ using the first
derivative bound. This proves the conditional estimate.
\end{proof}

\paragraph{Exciting the centre.}
More generally, replace the independent $W$ by a random $W'$ of
arbitrary law with finite second moment, independent of $Y$.
First compare $Y+\sigma W'$ with an independently translated copy
of $X$ by \eqref{eq:fixed-barycenter} applied to each translated
window. If $\mathbb E W'=0$, the linear term in translating $X$
averages to zero, giving local error $C_{\lambda V}(1+\mathbb E|W'|^2)/n$.
For any nonzero one-variable polynomial $P$ of degree at most $L$,
the normalized vector $P(W)\Psi_n$ uses the tilted Gaussian of
density $|P(w)|^2 e^{-|w|^2}/(\pi\mathbb E|P(W)|^2)$ in place of
$W$. Its second moment is at most $L+1$, since multiplication by
$w$ takes $w^j/\sqrt{j!}$ to $\sqrt{j+1}\,w^{j+1}/\sqrt{(j+1)!}$.
The first derivative bound and
$\mathbb E|W'|\le(\mathbb E|W'|^2)^{1/2}$ give, uniformly in $P$,
\begin{equation}
 \sup_{|A|\le1,\ A\ {\rm local\ in}\ D}
 |\mathbb E_{P,n}A-\mathbb E_n A|
 \le C_{\lambda V}\big(n^{-1}+\sqrt{(L+1)/n}\big).
 \label{eq:growing-dipoles}
\end{equation}
For a single power $P(w)=w^L$ the tilted Gaussian has mean zero,
and the bound improves to $C_{\lambda V}(L+2)/n$.
Thus \eqref{eq:growing-dipoles} and its improvement give local indistinguishability for $L=o(n)$ in this
centre-of-mass family. Higher power sums and correlations between
arbitrary separated spatial tests require different information.

\section{An exterior covariance estimate}\label{outer}
The same angular integration that removed the cutoff in
Section~\ref{sec:fixed-edge} gives a position estimate with explicit
dependence on the radius. Here $N=n+1$, $m=3$, $a=3\pi$,
$K=3(N-1)$ and $r_N=\sqrt{(K+1)/a}$. Put
$\Cov(A,B)=\E_N[AB]-\E_N[A]\E_N[B]$.

\begin{proposition}\label{outerprop}
Let $b,d>0$ and $b+d/2\ge r_N$. For bounded measurable $A,B$,
suppose $B$ depends only on the points with $|z|\ge b+d$. Then
\[
 |\Cov(A,B)|\le 128a(1+b)\|A\|_\infty\|B\|_\infty e^{-ad^2/8}.
\]
\end{proposition}
\begin{proof}
Set $L=b+d$. The gamma mixture for $a|z_1|^2$ has shapes at most
$K+1$. For $t=a(r_N/L)^2$ we have $0<t<a$ and
\[
 \mathbb P(|z_1|\ge L)\le e^{-(a-t)L^2}(a/t)^{K+1}
 \le e^{-a(L-r_N)^2}.
\]
The last step uses $\log(L/r_N)\le L/r_N-1$. The probability $u$
that any point is in the exterior thus satisfies
$u\le\min\{1,N e^{-ad^2/4}\}$. Since $N\le ar_N^2$, when $d\le b$
we get $u\le\sqrt N e^{-ad^2/8}\le2\sqrt a\,b\, e^{-ad^2/8}$.
When $d>b$ we have $N\le4ad^2$, and $x e^{-x}\le1$ at $x=ad^2/8$
gives $u\le32 e^{-ad^2/8}$. In both cases $u\le32a(1+b)e^{-ad^2/8}$.
Subtract the value $B_0$ on an empty exterior. Then $B-B_0$
is supported on an event of probability $u$, and
$|\E_N[(A-\E_N A)(B-B_0)]|\le4\|A\|_\infty\|B\|_\infty u$.
\end{proof}
The midpoint restriction matters. For fixed $b,d$ and growing $N$
it eventually fails. Extending the estimate to arbitrary interior
separations is a different question. Theorem~1 of
Boursier and Lebl\'e \cite{fluid} concerns limit points at
$0<\beta\le2$. It does not supply the missing interior estimate
at $\beta=6$.

\section{What the formal verification covers}\label{formal}
The Lean 4.19.0 supplement uses the position law with $m=3$ and
$a=3\pi$. The scaling $w_i=z_i/\sqrt{n/\pi}$ matches the preceding
calculations. An index $r$ in a word represents $S_{r+1}$. The
results \texttt{exact\_ratio}, \texttt{first\_ratio} and
\texttt{outer\_covariance} check \eqref{eq:fixed-edge-identity}
at $m=3$, the exact ratio at depth one, and Proposition~\ref{outerprop}
directly in that model.

\paragraph{Radial recursion.}
The file \texttt{Radial.lean} proves \eqref{radial} and
$h_0=1$ for the polynomial $\Delta_n^3$ with no analytic estimates
assumed. Its measure has Gaussian weight $e^{-\alpha\sum|z_i|^2}$
with $\alpha=3\pi$. In $y=\sqrt{\alpha}\,z$, the unscaled differential
sum $W_{ab}=\sum_i z_i^a\partial_{z_i}^b$ becomes
$\alpha^{(b-a)/2}\sum_i y_i^a\partial_{y_i}^b$.
The common factor from $\Delta_n^3$ and the volume cancels against
the partition integral. Thus \texttt{hRad} uses $W_{rr}/k^r$ and
\texttt{jRad} divides the normalized pairing of $W_{r,r+1}$ and
$W_{1,2}$ by $\alpha k^{r+2}$. This change of variables is explained
here on paper. The Lean checks do not establish the estimates of
Lemmas~\ref{frame} and~\ref{leak} or the limiting assertions of Section~\ref{operators}.
In particular the estimate on the last inner product in
\eqref{radial} is a separate mathematical step.

\paragraph{The fluctuation argument.}
In Section~\ref{proof}, \texttt{integration\_by\_parts} proves
\eqref{eq:ibp} for all words and all positive orders. It first
computes the Gaussian inner product on multivariate monomials,
then iterates adjointness using the binomial recurrence. Factoring
the Vandermonde along one coordinate identifies the resulting
derivatives with the polynomial slices. At a collision the weight
vanishes, and assigning zero to the derivative quotient gives the
same weighted integrand.

\newpage
\subsection*{The two analytic inputs}
Two analytic estimates enter the statements of the Lean results
\texttt{inner\_with\_boundary} and \texttt{orbital\_with\_boundary}.
\begin{enumerate}
\item \texttt{LoweredEnergy} requires, for every fixed pair of
power-sum monomials with $\deg P<\deg Q$,
\[
 \sup_{n\text{ large}} n\|M_Q^*(P f)\|^2<\infty .
\]
The argument in Section~\ref{proof} applies with
$p=\deg Q-\deg P$. Taking $P=1$ and $Q=S_p$ gives the second
vector needed in \eqref{eq:ibp}. The code identifies the matrix
element with the inner product of these two explicit polynomials.
\item \texttt{BoundaryInput} requires a continuous cutoff
$0\le\chi\le1$, equal to one on $|w|\le5$ and zero for $|w|\ge6$.
For fixed $u,v\ge0$ set
\[
 T=\sum_i\chi(w_i)\bar w_i^u w_i^v
       -n\mathbf{1}_{\{u=v\}}/(u+1).
\]
The four expectations $\E_n\exp(\pm\Re T\pm\Im T)$ must stay
bounded. A smooth radial choice satisfies this by
\cite[preprint, Section~4.4]{lsfluct}, applied to each signed real test.
\end{enumerate}
The code removes this cutoff using a Gaussian tilt, derives
\eqref{eq:centered}, expands all derivatives, and proves the rate
relative to the combinatorial Gaussian pairing. A finite Newton
recurrence gives the binomial coefficient. The two input estimates
are justified on paper. The supplement does not formalize their
derivation from the cited literature. The explicit depth-two
constants and Proposition~\ref{center} also remain written proofs.

\paragraph{Reproducibility and contributions.}
The verification bundle contains Lean sources, named theorem lists,
a kernel replay script and exact finite tests. The replay checks
637 named results from the main development and 29 further results
for the radial recursion. The recorded dependencies on axioms are
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
Axioms and hypotheses of a theorem are separate checks.
The external gap development is not imported or rebuilt here.
The finite tests compare two constructions of the pair Hamiltonian
in 23 homogeneous blocks for $2\le n\le4$. They also check
\eqref{radial} for $1\le n\le6$ and $0\le r\le3n+1$
and compare two computations of matrix elements for 544
monomial pairs. These calculations make no asymptotic inference.

Mingon Kim selected the research direction and the inverse temperature.
OpenAI Codex developed the mathematical arguments, wrote and ran the
Lean and finite checks, drafted and integrated the manuscripts, and
checked the bibliographic data. The verification bundle is available
from the author.

\clearpage
\raggedright

\end{document}